\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Sharp Competitive Ratio for Linear Search with a Biased Coin},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cost}{\mathcal{C}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\UU}{\mathcal{U}}
\newcommand{\events}{\mathcal{E}}
\newcommand{\sel}{\mathcal{S}}

\title{The Sharp Competitive Ratio for Linear Search\\ with a Biased Coin}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A searcher on the real line has one toss of a coin with prescribed
probabilities $p$ and $q=1-p$. For every $1/2\le p<1$, we prove that the
optimal worst-case ratio of expected travel distance to target distance is
\[
  1+\min_{r>1}
  \frac{r^2+r\sqrt{(2p-1)^2r^2+4pq}}{r-1}.
\]
Two alternating geometric searches with a common expansion factor and
different initial radii attain this ratio. The lower bound holds for
arbitrary continuous trajectories. Its main difficulty is that the more
probable trajectory may turn more often than the other. We compare the
order of turns by distance on each side with their order in time along
each trajectory. Alternation forces certain differences of turn indices
to be odd, which lets us compensate for unequal turn counts in a sum of
logarithmic inequalities. This resolves the single biased coin case of
a question of Krizanc.
\end{abstract}

\section{Introduction}

A searcher starts at the origin and looks for a target on the real line.
The searcher knows that the target is at distance at least one, but
learns nothing else about its location until reaching it. The optimal
deterministic competitive ratio is $9$ \cite{beck-newman}. With
unrestricted randomness the optimum drops to approximately $4.5911$
\cite{kao-reif-tate}. How much of this improvement can a searcher
obtain from one coin toss?

Krizanc \cite[Theorems~3.1 and~3.2]{krizanc} proved that a fair coin
gives the sharp ratio $4+2\sqrt{2}$. More generally, a budget of $k$
fair bits permits a uniform choice from a multiset of $2^k$ trajectories,
and Krizanc determined the optimum for every such budget
\cite[Corollary~4.3]{krizanc}. A single biased coin fixes the probabilities
of the two trajectories in advance. For example, a coin of bias $3/4$
can be simulated by two fair bits, but the two-bit optimum allows
four distinct trajectories. Krizanc asked for the optimum under a
prescribed bias as part of a question about nonuniform sources of
randomness \cite[Section~5, Open Problem~1]{krizanc}.

\paragraph{Model.}
A deterministic trajectory is a continuous map $S\colon[0,\infty)\to\R$
with $S(0)=0$, describing the search in the absence of a hit. For a
target $t$ with $|t|\ge1$, let $C(S,t)$ be the length of the path up to
its first visit to $t$, with value $+\infty$ if the visit never occurs.
The target is fixed independently of the toss. We label the outcomes
so that $1/2\le p<1$ and $q=1-p$. The outcomes
specify trajectories $A$ and $B$, respectively. Since there is no
feedback before a hit, the toss can be made at the start. Write
\[
  \cost_p(A,B;t)=pC(A,t)+qC(B,t),\qquad
  R(p)=\inf_{A,B}\ \sup_{|t|\ge1}\frac{\cost_p(A,B;t)}{|t|}.
\]

\begin{theorem}\label{thm:main}
For every $1/2\le p<1$ and $q=1-p$,
\begin{equation}\label{eq:main}
  R(p)=1+\min_{r>1}
       \frac{r^2+r\sqrt{(2p-1)^2r^2+4pq}}{r-1}.
\end{equation}
The minimum exists. For any minimizing $r$, the following pair attains
the infimum over trajectories. Both searches make excursions from zero
and back, alternating sides and starting to the right. On excursion
$n=0,1,\ldots$, search $A$ uses radius $r^n$ and search $B$ uses
radius $cr^n$, where $1<c\le r$ is given by~\eqref{eq:offset}.
\end{theorem}

The value is unchanged if one allows an additive constant in the cost
bound as in \cite[Definition~2.2]{krizanc}. Indeed, suppose
$\cost_p(A,B;t)\le \rho|t|+M$ for all eligible targets, with $M\ge0$.
Dividing both trajectories' spatial coordinates by $s\ge1$ gives
\[
  \cost_p(A/s,B/s;t)=s^{-1}\cost_p(A,B;st)
  \le (\rho+M/s)|t|.
\]
Letting $s$ tend to infinity gives $R(p)\le\rho$. The reverse comparison
follows by taking $M=0$.

\begin{corollary}\label{cor:bias}
The ratio $R(p)$ increases strictly from $4+2\sqrt{2}$ at $p=1/2$
to a limit of $9$ as $p$ tends to one.
\end{corollary}

\begin{proof}
At $p=1/2$ the fraction in~\eqref{eq:main} is
$r(r+1)/(r-1)=3+(r-1)+2/(r-1)$, minimized at $r=1+\sqrt{2}$.
The radicand is $1+(2p-1)^2(r^2-1)$, strictly increasing in $p$ for
each $r>1$. Comparing two biases at a minimizer for the larger one
proves strict increase. The fraction is at least
$2pr^2/(r-1)\ge8p$, while its value at $r=2$ tends to $8$.
\end{proof}

\paragraph{The lower bound.}
On each side of the origin, merge the turns of the two searches by
increasing distance, as in \cite[Section~3.2, Lemma~3.3]{krizanc}.
When a target moves just beyond a turn, the corresponding trajectory
must complete two more excursions. Their contribution to the expected
cost depends on which trajectory made the turn. We keep track of this
dependence by using two orders at once. Each turn after the first
on its side contributes a logarithmic inequality involving its
predecessor in the merged list and its successor in time.

The first choice of weights makes the logarithms telescope up to
bounded boundary terms. It also leaves a constant $-m$ per turn of $A$
and $+m$ per turn of $B$, where $m\ge0$. At the fair bias $m=0$.
For unequal probabilities, an excess of turns of $A$ can overwhelm
the strict margin in the inequalities. To recover this loss we match
each sufficiently late turn of $B$ to the last preceding turn of $A$
on its side. A forward step of $d\ge3$ in the matched indices allows
a local change of weights worth at least $(2d-4)m$. The steps are
odd and can be negative. An interval selection lemma shows that
changes on disjoint intervals of $A$ suffice even when the matched
indices move backward. This argument imposes no asymptotic condition
on the relative numbers of turns.

\section{The geometric pair}\label{sec:upper}

For alternating excursions from the origin and back, the cost of
finding a target of radius $x$ is $x$ plus twice the sum of the radii of
all completed excursions. We therefore work with half the excess over
one in the competitive ratio. For a common expansion factor $r$, the
two searches produce two families of cost peaks, one just beyond each
search's turning radii. We choose the relative scale $c$ to balance
these peaks. For $r>1$ set
\begin{equation}\label{eq:H}
 H(r)=\frac{r^2+r\sqrt{(2p-1)^2r^2+4pq}}{2(r-1)}.
\end{equation}
This is the unique $H>p(1+r)$ satisfying
\begin{equation}\label{eq:product}
 \left(1-\frac{p(1+r)}H\right)
 \left(1-\frac{q(1+r)}H\right)=r^{-2}.
\end{equation}
Indeed, on this range the left side increases strictly from zero to one,
and the larger root of the resulting quadratic is~\eqref{eq:H}.
For the moment fix any $r>1$, put $H=H(r)$, and define
\begin{equation}\label{eq:offset}
 c=\left(1-\frac{q(1+r)}H\right)^{-1}.
\end{equation}
Since $p\ge q$, the second factor in~\eqref{eq:product} is at least
as large as the first, hence at least $1/r$. Thus $1<c\le r$.

\begin{proposition}\label{prop:upper}
For every $r>1$, the geometric pair of Theorem~\ref{thm:main} with
scale factor~\eqref{eq:offset} has expected cost at most $(1+2H(r))|t|$
for every $|t|\ge1$.
\end{proposition}

\begin{proof}
Both searches go right on even indices and left on odd indices.
Fix a target of radius $x\ge1$ and choose the unique integer $n$ of
the target side's parity with $r^n\le x<r^{n+2}$. For an upper bound
on completed radii, count all excursions before the first one on the
target side of radius \emph{strictly greater} than $x$. This convention
also bounds the cost at a turning point. Extend the geometric sums
back to index $-\infty$. Every negative index has radius at most one
for both searches, so the extension only adds terms.

For $r^n\le x<cr^n$, the sums for $A$ and $B$ end at indices $n+1$
and $n-1$, respectively. For $cr^n\le x<r^{n+2}$, both end at $n+1$.
Summing the series and dividing by the left endpoint of each interval
gives
\[
 \frac{\cost_p(A,B;t)-x}{2x}\le
 \begin{cases}
  \displaystyle\frac{pr^2+qc}{r-1}, & r^n\le x<cr^n,\\[6pt]
  \displaystyle\frac{qr^2+pr^2/c}{r-1}, & cr^n\le x<r^{n+2}.
 \end{cases}
\]
The choice of $c$ equalizes these bounds. In fact,
\eqref{eq:product} and~\eqref{eq:offset} give
\[
 p(1+r)=H(1-c/r^2),\qquad q(1+r)=H(1-1/c).
\]
Substitution yields $H$ in both cases.
\end{proof}

\subsection{Identities at the minimum}\label{sec:parameters}

The function $H(r)$ is smooth and tends to infinity both as $r\downarrow1$
and as $r\to\infty$. Henceforth fix a minimizer $r$ and use $H=H(r)$,
$c$ from~\eqref{eq:offset}, and $L=\log r$. All logarithms are natural.
For $w\in\{p,q\}$ define
\[
 f_w=-\log\left(1-\frac{w(1+r)}H\right),\qquad
 a_w=\frac{wr}{H-w(1+r)},\qquad a=a_p,\quad b=a_q .
\]
The following identities determine the weights in the lower bound.

\begin{lemma}\label{lem:parameters}
We have
\begin{align}
 f_p+f_q&=2L, & a+b&=2, & 0<b&\le1\le a<2, \label{eq:balance}\\
 e^{f_w}&=1+(1+1/r)a_w, & r(r-2)&=ab, & 2<r&\le1+\sqrt{2}.
 \label{eq:algebra}
\end{align}
Moreover, with $m=f_q-bL$,
\begin{equation}\label{eq:residual}
  m\ge0,\qquad f_p-aL=-m,\qquad f_q-bL=m .
\end{equation}
\end{lemma}

\begin{proof}
Taking logarithms in~\eqref{eq:product} gives $f_p+f_q=2L$.
Along the curve $H(r)$, differentiate this identity with respect to
$\log r$. At the minimum $H'(r)=0$, so the derivative of $f_w$ is
$a_w$. This gives $a+b=2$, and the bounds follow from $a\ge b>0$.
The formula for $e^{f_w}$ follows directly from the definitions.
Multiplying it for $p$ and $q$ yields
\[
 r^2=3+2/r+(1+1/r)^2ab .
\]
Since $r^2-3-2/r=(r+1)^2(r-2)/r$, we obtain $r(r-2)=ab$.
Now $0<ab\le1$ gives the bounds on $r$.

By concavity of $x\mapsto\log(1+(1+1/r)x)$ on $[0,1]$,
\[
 f_q\ge b\log(2+1/r)\ge b\log r ,
\]
where the second inequality uses $r\le1+\sqrt{2}$. The remaining
identity in~\eqref{eq:residual} follows from~\eqref{eq:balance}.
\end{proof}

\section{Inequalities for arbitrary trajectories}\label{sec:turns}

Suppose, towards a contradiction, that some pair satisfies
\begin{equation}\label{eq:hypothesis}
  \cost_p(A,B;t)\le (1+2H_0)|t|\quad (|t|\ge1)
  \qquad\text{for some }0<H_0<H .
\end{equation}
Both probabilities are positive. Each trajectory therefore reaches
every eligible target at finite cost.

\subsection{Reduction to excursions}

\begin{lemma}\label{lem:reduction}
A continuous trajectory reaching every eligible target at finite cost
can be replaced, without increasing any of these costs, by straight
excursions from zero and back on alternating sides. All excursion
radii are at least one, and on each side they increase strictly to
infinity.
\end{lemma}

\begin{proof}
The path has finite length on each compact initial time interval.
Indeed, its image there is bounded, and it reaches a target outside
that image later at finite cost. Consider the components of the set of
times at which the path is away from zero. Each component lies on one
side in space and ends in a return to zero, since there are still targets
to reach on the other side. The maximum radius $z$ on its closure
is attained, and the length traveled there is at least $2z$.

Keep only components with $z\ge1$. There are finitely many of them
up to any fixed time, so they can be listed chronologically. On each
side keep the first component and then only those setting a new
record for that side. By continuity, every discarded component
visits no new eligible target. The remaining list has infinitely many
records on each side, so each consecutive run on one side is finite.
Replace the whole run by a straight excursion to its largest radius
and back.

If a target is first reached in a given run, the replacement reaches
it after completing the preceding runs and traveling its radius.
Each preceding run costs at most the length of the corresponding
original components, and the original travel from the start of the
given run to the hit was at least the target radius. This proves the
pointwise cost comparison, including for paths with infinitely many
small returns to zero.
\end{proof}

\subsection{Two orders of the turns}

Apply Lemma~\ref{lem:reduction} to both trajectories. Denote their
excursions, also called turns, by $A_0,A_1,\ldots$ and $B_0,B_1,\ldots$.
A turn $e$ has a side, a radius $x_e$, and a probability $w_e$ equal
to $p$ on $A$ and $q$ on $B$. We use the following two neighbors of $e$.
\begin{itemize}
 \item $e^+$ is the next turn on the same trajectory, on the opposite
 side of the origin.
 \item $e^-$ is the preceding turn, when it exists, in the list of
 all turns on the side of $e$, merged by increasing radius. At equal
 radii we put $A$ first.
\end{itemize}
In particular, the two operations need not be inverses.

Fix a side and write $F(x)$ for the expected sum of completed
excursion radii for a target at distance $x\ge1$ on that side.
At $x=1$ the only contributions are the initial excursions of searches
starting on the other side. As $x$ passes $x_e$, the trajectory of
$e$ must complete both $e$ and $e^+$ before it can reach the target.
Thus the contribution to the jump is $w_e(x_e+x_{e^+})$.
Process simultaneous jumps in the merged order. Let $v_e$ be the
running sum just after the jump for $e$, divided by $H_0$.

Since the expected cost is $x+2F(x)$, we have $F(x)\le H_0x$.
Taking the limit from above at $x_e$ bounds the running sum even
after all jumps at that radius. In particular,
\begin{align}
 \frac{w_e}{H_0}(x_e+x_{e^+})&\le v_e\le x_e,
       \label{eq:size}\\
 v_e&=v_{e^-}+\frac{w_e}{H_0}(x_e+x_{e^+})
       \quad\text{if $e^-$ exists}. \label{eq:jump}
\end{align}
The $v_e$ increase strictly along each merged list. Fix
$K>\max\{1,H_0/q\}$. Then
\begin{equation}\label{eq:adjacent}
  K^{-1}x_e\le x_{e^+}\le Kx_e .
\end{equation}
Indeed, the upper bound follows from~\eqref{eq:size}. Applying it at
$e^+$ gives the lower bound because $x_{(e^+)^+}>x_e$.

\subsection{A logarithmic inequality}

For $\lambda,s,t>0$ put
\[
 D_\lambda(s,t)=s\log\frac{(1+\lambda)s}{s+t}
           +t\log\frac{(1+\lambda)t}{\lambda(s+t)}.
\]
In particular $D_\lambda(1,\lambda)=0$. For a turn with a merged
predecessor define
\[
 T_e(s,t)=s\log\frac{v_e}{v_{e^-}}+t\log\frac{v_e}{v_{e^+}} .
\]
Here $s,t$ weight the two orders. The freedom to choose them separately
at each turn will be essential.

\begin{lemma}\label{lem:log}
There is a constant $\eta>0$ such that for every turn $e$ with a
merged predecessor and all $s\ge1$, $t>0$, writing $w=w_e$, we have
\begin{equation}\label{eq:log}
 T_e(s,t)\ge s f_w-tL-D_{a_w}(s,t)+\eta .
\end{equation}
\end{lemma}

\begin{proof}
Set $\alpha_0=w/H_0$ and $\alpha=w/H$. By~\eqref{eq:size},
$0<\alpha<\alpha_0\le x_e/(x_e+x_{e^+})<1$. Using $x_e\ge v_e$
and $x_{e^+}\ge v_{e^+}$ in~\eqref{eq:jump} gives
\[
 v_e\ge\frac{v_{e^-}+\alpha_0v_{e^+}}{1-\alpha_0}
 \ge \frac{1-\alpha}{1-\alpha_0}
          \frac{v_{e^-}+\alpha v_{e^+}}{1-\alpha}.
\]
Take $\eta=\min_{w\in\{p,q\}}\log((1-w/H)/(1-w/H_0))>0$.
Apply the weighted arithmetic--geometric mean inequality to the
last fraction with proportions $s/(s+t)$ and $t/(s+t)$. Taking
logarithms and multiplying by $s+t$ gives
\[
 T_e(s,t)\ge(s+t)\eta
   +s\log\frac{s+t}{s(1-\alpha)}
   +t\log\frac{\alpha(s+t)}{t(1-\alpha)} .
\]
Now $(1+a_w)/(1-\alpha)=e^{f_w}$ and
$\alpha(1+a_w)/(a_w(1-\alpha))=1/r$.
Substituting these identities and using $s+t\ge1$
gives~\eqref{eq:log}.
\end{proof}

\section{Finite sums and the imbalance in turn counts}\label{sec:finite}

Initially assign $(s_e,t_e)=(1,a_{w_e})$ at every turn with a
predecessor. By~\eqref{eq:residual}, the right side of~\eqref{eq:log}
is then $\eta-m$ on $A$ and $\eta+m$ on $B$. We identify finite
sets of turns on which the sum of the left sides is bounded above.
The remaining task will be to offset the term $-m$ for each excess
turn of $A$.

For all sufficiently large $j$, let $A_{i_j}$ be the last turn of
$A$ preceding $B_j$ in the merged list on the side of $B_j$.
Thus $A_{i_j}$ need not be the immediate predecessor of $B_j$.
The radii on both sides of each search tend to infinity, so we can
fix $j_0$ such that $i_j$ exists for every $j\ge j_0$, and we have
$i_j\to\infty$. Since $B_j$ and $B_{j+1}$ lie on opposite sides,
\begin{equation}\label{eq:odd}
 d_j=i_{j+1}-i_j\quad\text{is odd}.
\end{equation}
The two sides have separate lists, so $d_j$ can be negative.

Choose $N>j_0$ at which $I=i_N$ is a strict record among
$i_{j_0},\ldots,i_N$. There are arbitrarily large such $N$.
Take the prefixes
\[
 A_0,\ldots,A_I,\qquad B_0,\ldots,B_N
\]
and omit the first turn in each of the two full merged lists.
Let $\events_N$ be the resulting set. For all sufficiently large
records both omitted turns belong to the prefixes, so
$|\events_N|=I+N$. All bounds denoted by $O(1)$ below are uniform
over these records.

\begin{lemma}\label{lem:boundary}
For the initial weights,
\begin{equation}\label{eq:initial}
  \eta(I+N)+m(N-I)+O(1)
   \ \le\ \sum_{e\in\events_N}T_e(1,a_{w_e})\ \le\ O(1).
\end{equation}
\end{lemma}

\begin{proof}
The lower bound follows by summing~\eqref{eq:log} and accounting for
the two fixed omissions. For the upper bound put $X=x_{B_N}$.
The definition of $I$ and~\eqref{eq:adjacent} give
\[
  x_{A_I}\le X\le x_{A_{I+2}}\le K^2 x_{A_I}.
\]
Within either prefix the radii increase on each parity class, and
the penultimate radius is at most $K$ times the last one. Every
included radius is therefore at most $KX$. Also, by~\eqref{eq:size}
and~\eqref{eq:adjacent}, each of $v_{A_{I+1}}$ and $v_{B_{N+1}}$
lies between positive constant multiples of $X$.

On each side the terms $\log(v_e/v_{e^-})$ are nonnegative. Even
if some turns are missing, we can bound their sum from above by
including all turns with predecessors up to the last included turn
on that side. The two telescoping sums together give at most
$2\log X+O(1)$. In chronological order the other terms sum to
\begin{align*}
 \sum_{e\in\events_N} a_{w_e}\log\frac{v_e}{v_{e^+}}
 &= a\log\frac{v_{A_0}}{v_{A_{I+1}}}
   +b\log\frac{v_{B_0}}{v_{B_{N+1}}}+O(1)\\
 &= -2\log X+O(1),
\end{align*}
since the omissions are fixed and $a+b=2$. Adding the bounds proves
the claim.
\end{proof}

If $m=0$, the bounds in~\eqref{eq:initial} already contradict $\eta>0$.
In general we will
increase the sum of the right sides of~\eqref{eq:log} by at least
$m(I-N)-O(1)$ without increasing the sum of the left sides. We
first show how to locate enough disjoint intervals of $A$ indices.

\subsection{Selecting forward steps}

\begin{lemma}\label{lem:selection}
Let $i_0,\ldots,i_n$ be any integers with odd consecutive differences
$d_j=i_{j+1}-i_j$. There is a set $\sel$ of steps with $d_j\ge3$
such that the intervals $[i_j+2,i_{j+1})$ for $j\in\sel$ are pairwise
disjoint and
\begin{equation}\label{eq:selection}
  \sum_{j\in\sel}(2d_j-4)\ge i_n-i_0-n .
\end{equation}
\end{lemma}

\begin{proof}
If $i_n\le i_0$, take $\sel=\varnothing$. Otherwise the intervals
$[i_j,i_{j+1})$ of positive steps cover $[i_0,i_n)$, since each
point of the latter interval is passed on a forward step. Take an
inclusion-minimal subcover, keeping the full intervals, and order
its members by left endpoint. Both endpoints increase strictly,
since containment would make one member redundant. Nonconsecutive
members are disjoint, since if they overlapped, their union would
cover an intervening member.

Let $d$ range over the lengths of the members and $o$ over the
lengths of intersections of consecutive members, counting zero for
disjoint pairs. The union has length $\sum d-\sum o$. Since the
subcover has at most $n$ members,
\begin{equation}\label{eq:cover}
 i_n-i_0-n\le\sum(d-1)-\sum o .
\end{equation}
Form blocks by joining consecutive members exactly when $o\ge3$.
After deleting the first two units of each member and discarding
members of length one, the remaining intervals in distinct blocks
are disjoint.

A singleton block of length one contributes zero to $\sum(d-1)$.
For a singleton of length $d\ge3$ select its step, earning
$2d-4\ge d-1$. In a block with $h\ge2$ members, each length exceeds
an adjacent overlap of at least three, so oddness gives $d\ge5$.
Select either the odd or the even positions within the block,
whichever gives the larger sum of $2d-4$. The selected members are
disjoint and give at least $\sum(d-2)$ over the block. The internal
overlaps sum to at least $3(h-1)\ge h$. Thus the gain covers
$\sum(d-1)$ less the internal overlaps. Summing over blocks and
dropping the subtractions for overlaps between blocks in~\eqref{eq:cover}
proves~\eqref{eq:selection}.
\end{proof}

\section{Adjusting the weights}\label{sec:changes}

We now show why the intervals in Lemma~\ref{lem:selection} start
two indices after $i_j$. For $d_j\ge3$, the turn $A_{i_j+2}$ is
the first turn of $A$ following $B_j$ on its side. At the other
end, $A_{i_{j+1}}$ precedes $B_{j+1}$ on the opposite side.
These comparisons let us change the weights on the intervening
turns while controlling both ends of a telescoping sum.

The following scalar bounds quantify the change. Their proof is
given in Section~\ref{sec:scalar}.
\begin{lemma}\label{lem:scalar}
With the parameters of Lemma~\ref{lem:parameters}, put
$\delta=3b/(1+4b)$, so $0<\delta\le3/5<a$. Then
\begin{align}
 G&=2\delta L-D_a(1+\delta,a-\delta)
            -D_b(1,b+\delta)-D_b(1+\delta,b)\ge2m,
            \label{eq:G}\\
 J&=\delta L-D_a(1,a-\delta)\ge2m. \label{eq:J}
\end{align}
\end{lemma}

\begin{lemma}\label{lem:changes}
Fix a sufficiently large record $N$ as in Section~\ref{sec:finite}.
Let $\sel\subseteq\{j_0,\ldots,N-1\}$ consist of steps with
$d_j\ge3$ and pairwise disjoint intervals $[i_j+2,i_{j+1})$.
There are weights $s_e\ge1$, $t_e>0$ on $\events_N$ for which,
relative to the initial weights, the sum of the left sides
of~\eqref{eq:log} does not increase and the sum of the right sides
increases by at least
\[
 m\sum_{j\in\sel}(2d_j-4).
\]
\end{lemma}

\begin{proof}
First consider one selected step. Write $i=i_j$, $k=i_{j+1}$,
and $d=k-i$. Add the following increments to the initial weights,
with the last row empty when $d=3$.
\[
 \begin{array}{lrr}
 \hline
 \text{Turn}&\Delta s&\Delta t\\
 \hline
 B_j                         &0&+\delta\\
 B_{j+1}                     &+\delta&0\\
 A_{i+2}                     &+\delta&-\delta\\
 A_h,\quad i+3\le h<k        &0&-\delta\\
 \hline
 \end{array}
\]
The two $B$ turns have preceding $A$ turns on their respective sides,
and every affected $A$ turn has an earlier turn on its own side.
Also $k\le I$ by the choice of a record. Thus all affected turns
belong to $\events_N$.

By linearity, the change in the sum of the left sides divided by
$\delta$ is
\begin{align*}
 &\log\frac{v_{B_j}}{v_{B_{j+1}}}
 +\log\frac{v_{B_{j+1}}}{v_{(B_{j+1})^-}}
 +\log\frac{v_{A_{i+2}}}{v_{(A_{i+2})^-}}
 -\sum_{h=i+2}^{k-1}\log\frac{v_{A_h}}{v_{A_{h+1}}}\\
 &\hspace{25mm}=\log\frac{v_{B_j}\,v_{A_k}}
                   {v_{(A_{i+2})^-}\,v_{(B_{j+1})^-}}\le0 .
\end{align*}
Indeed, $B_j$ precedes $A_{i+2}$ in one merged list and $A_k$
precedes $B_{j+1}$ in the other. The predecessor values in the
denominator are therefore at least $v_{B_j}$ and $v_{A_k}$,
respectively. This uses only the merged order and allows ties and
intervening turns.

On the right, the two increases in $s$ contribute
$\delta(f_p+f_q)=2\delta L$. There are $d-2$ decreases and one
increase in $t$, contributing $(d-3)\delta L$. After deducting the
$D$ terms, the gain from the two $B$ turns and $A_{i+2}$ is $G$.
Each further $A$ turn contributes $J$. By Lemma~\ref{lem:scalar}
the total gain is
\[
 G+(d-3)J\ge(2d-4)m .
\]

Now apply all selected changes. The affected $A$ indices are
disjoint. A $B$ turn can receive one increase in each variable.
When both occur at the same turn, the mixed derivative
\[
 \frac{\partial^2 D_b}{\partial s\,\partial t}=-\frac1{s+t}
\]
is negative. Integrating over $[1,1+\delta]\times[b,b+\delta]$
and using $D_b(1,b)=0$ yields
\[
 D_b(1+\delta,b+\delta)\le D_b(1+\delta,b)+D_b(1,b+\delta).
\]
Thus the combined gain is at least the sum of the individual gains.
All weights remain admissible since $\delta<a$, and the changes on
the left add by linearity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:upper} at a minimizer gives the upper bound.
Under~\eqref{eq:hypothesis}, the parity condition~\eqref{eq:odd}
allows us to apply Lemma~\ref{lem:selection} to $i_{j_0},\ldots,i_N$
at each sufficiently large record $N$.
By Lemmas~\ref{lem:boundary} and~\ref{lem:changes}, the modified
left sides still sum to at most a constant independent of $N$.
The sum of the modified right sides is at least
\begin{align*}
 &\eta(I+N)+m(N-I)+m\bigl(I-i_{j_0}-(N-j_0)\bigr)+O(1)\\
 &\qquad=\eta(I+N)+O(1).
\end{align*}
Here we used $m\ge0$ to multiply~\eqref{eq:selection}. Since
$\eta>0$ and the records are unbounded, this contradicts
Lemma~\ref{lem:log}.
The lower bound follows, and the geometric pair attains the infimum.
\end{proof}

\section{Proof of the scalar bounds}\label{sec:scalar}

We prove Lemma~\ref{lem:scalar} by bounding the logarithms in
$G-2m$ and $J-2m$ with rational functions. A change of variable
then reduces the two signs to positivity of polynomial coefficients.

The behavior as $b\downarrow0$ explains the scale of $\delta$.
Temporarily put $\delta=\theta b$ for fixed $\theta>0$.
Using $a=2-b$ and $r=1+\sqrt{1+ab}$, expansion at $b=0$ gives
\begin{align*}
 G&=b\bigl(2\theta\log 2-(1+\theta)\log(1+\theta)+\theta\bigr)
       +O(b^2),\\
 2m&=b(3-2\log 2)+O(b^2).
\end{align*}
In the first line only $D_b(1,b+\delta)$ contributes a term of
order $b$ among the three losses. The coefficient of $b$ in $G$
is maximized at $\theta=3$, where it equals the coefficient in $2m$.
The choice $\delta=3b/(1+4b)$ has this initial slope and stays below
$a$ on the whole interval.

\subsection{Rational lower bounds}

Return to $\delta=3b/(1+4b)$ and put
\[
 u=1+(1+1/r)b=c,\qquad v=\frac{r^2}{1+\delta/b}.
\]
Both are at least one, since $r>2$ and $\delta/b\le3$.
Expanding the losses in~\eqref{eq:G} gives
\begin{align*}
 D_a(1+\delta,a-\delta)
   &=(1+\delta)\log(1+\delta)+(a-\delta)\log(1-\delta/a),\\
 D_b(1,b+\delta)
   &=(b+\delta)\log(1+\delta/b)\\
   &\quad-(1+b+\delta)\log(1+\delta/(1+b)),\\
 D_b(1+\delta,b)
   &=(1+\delta)\log(1+\delta)\\
   &\quad-(1+b+\delta)\log(1+\delta/(1+b)).
\end{align*}
Use $m=\log u-b\log r$ and the identity
\[
 \frac{1+\delta}{1+\delta/(1+b)}=1+\frac{b\delta}{1+b+\delta}.
\]
Grouping terms in~\eqref{eq:G} and expanding~\eqref{eq:J} yields
\begin{align*}
 G-2m
 &=(b+\delta)\log v+2b\log(1+\delta)\\
 &\quad-2(1+b+\delta)\log\left(1+\frac{b\delta}{1+b+\delta}\right)\\
 &\quad-(a-\delta)\log(1-\delta/a)-2\log u,\\[3pt]
 J-2m
 &=(\delta+2b)\log r
   -(1+a-\delta)\log\frac{1+a}{1+a-\delta}\\
 &\quad-(a-\delta)\log(1-\delta/a)-2\log u .
\end{align*}

For $y>0$ define
\[
 h(y)=\frac{2(y-1)}{y+1},\qquad
 U(y)=\frac{(y-1)(y^2+10y+1)}{6y(y+1)} .
\]
For $y\ge1$ we have $h(y)\le\log y\le U(y)$. Indeed, setting
$z=(y-1)/(y+1)\in[0,1)$ and integrating the geometric series gives
\[
 \log y=2\sum_{k\ge0}\frac{z^{2k+1}}{2k+1}.
\]
The first term is $h(y)$. Replacing all denominators in the tail by
$3$ gives $2z+2z^3/(3(1-z^2))=U(y)$. For $0<y\le1$ we also have
$-\log y\ge-h(y)$ by applying the lower bound to $1/y$.

Use $\log(1+x)\le x$ for $x=b\delta/(1+b+\delta)$ and the preceding
rational bounds for all other terms. We get $G-2m\ge G_0$ and
$J-2m\ge J_0$, where
\begin{equation}\label{eq:rational}
\begin{aligned}
 G_0&=(b+\delta)h(v)+2b h(1+\delta)-2b\delta\\
    &\quad-(a-\delta)h(1-\delta/a)-2U(u),\\
 J_0&=(\delta+2b)h(r)
    -(1+a-\delta)U\left(\frac{1+a}{1+a-\delta}\right)\\
    &\quad-(a-\delta)h(1-\delta/a)-2U(u).
\end{aligned}
\end{equation}

\subsection{An integer coefficient calculation}\label{sec:coefficients}

Put $\zeta=a/r$. From~\eqref{eq:balance} and~\eqref{eq:algebra},
\[
 2/5<\sqrt{2}-1\le\zeta<1,\qquad r=2+\zeta b .
\]
Substituting $a=\zeta r$ into $a+b=2$ now gives
\[
 b=\frac{2(1-\zeta)}{1+\zeta^2},\qquad
 r=\frac{2(1+\zeta)}{1+\zeta^2}.
\]
Write $\zeta=Z/W$ with $W=5+5x$ and $Z=5+2x$.
This parametrization covers $(2/5,1)$ as $x$ ranges over the
positive reals. In the rest of this calculation the capital letters
$A,B,C,D,E,P,R,T$ denote integer polynomials in $x$. Set
\[
\begin{aligned}
 P&=W^2+Z^2, & B&=2W(W-Z), & A&=2P-B, & R&=2W(W+Z),\\
 D&=P+4B,    & E&=3B,      & C&=AD-EP,& T&=(P+A)D .
\end{aligned}
\]
Then $b=B/P$, $a=A/P$, $r=R/P$, $\delta=E/D$, and
\[
 v=\frac{R^2D}{P^2(D+3P)},\qquad
 u=\frac{PR+(R+P)B}{PR}.
\]
The following pairs give a numerator and denominator for $h(n/\ell)$
and $U(n/\ell)$, respectively.
\begin{align*}
 \HH(n,\ell)&=\bigl(2(n-\ell),\,n+\ell\bigr),\\
 \UU(n,\ell)&=\bigl((n-\ell)(n^2+10n\ell+\ell^2),\,6n\ell(n+\ell)\bigr).
\end{align*}
Each row of the next array contributes $MF/Q$ to the indicated
sum. The last two rows belong to both sums. Substitution
into~\eqref{eq:rational} gives
\[
\renewcommand{\arraystretch}{1.15}
\begin{array}{lrl}
 \hline
 \text{Sum}& M &(F,Q)\\
 \hline
 PDG_0& BD+EP  &\HH(R^2D,P^2(D+3P))\\
 PDG_0& 2BD    &\HH(D+E,D)\\
 PDG_0& -2BE   &(1,1)\\
 PDJ_0& EP+2BD &\HH(R,P)\\
 PDJ_0& EP-T   &\UU(T,T-EP)\\
 \text{Both}&-C   &\HH(C,AD)\\
 \text{Both}&-2PD &\UU(PR+(R+P)B,PR)\\
 \hline
\end{array}
\]
All denominators are positive for the parameters under consideration.
In particular $C=PD(a-\delta)>0$ and $T-EP=PD(1+a-\delta)>0$.

For each sum initialize $(N,S)=(0,1)$ and process the applicable
rows in order, without canceling factors, by the update
\begin{equation}\label{eq:update}
 (N,S)\longleftarrow(NQ+SMF,\,SQ).
\end{equation}
Thus $N/S$ represents the sum. Write $k$ for the least index with
$[x^k]N\ne0$. Integer expansion gives
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{lcccr}
 \hline
 \text{Sum}&\deg S&\deg N&k&
       \displaystyle\min_{k\le i\le\deg N}[x^i]N\\
 \hline
 PDG_0&24&28&2&393884330772775989961728000\\
 PDJ_0&30&34&1&1044626027025558348763279310016000\\
 \hline
\end{array}
\]
For reproducibility, the following pseudocode specifies the entire
coefficient expansion in~\eqref{eq:update}. In all polynomial
expressions above use arrays in ascending powers, starting with
$W=[5,5]$, $Z=[5,2]$, and one-entry arrays for constants.
Read missing entries as zero. Subtraction is addition after
multiplication by $[-1]$.
\begin{quote}
\small
\begin{verbatim}
add(F,Q):
    return [F[i]+Q[i] for i = 0,...,max(len(F),len(Q))-1]

mul(F,Q):
    V = array of len(F)+len(Q)-1 zeros
    for i = 0,...,len(F)-1:
        for j = 0,...,len(Q)-1:
            V[i+j] = V[i+j] + F[i]*Q[j]
    return V

for each sum:
    N = [0]
    S = [1]
    for (M,(F,Q)) in the rows for this sum:
        N = add(mul(N,Q), mul(mul(S,M),F))
        S = mul(S,Q)
    remove trailing zeros from N and S
    k = first index with N[k] nonzero
    report len(S)-1, len(N)-1, k, min(N[k:])
\end{verbatim}
\end{quote}
In each case every coefficient from degree $k$ to the leading
degree is positive. Hence $N>0$ for $x>0$. Since $S$ and $PD$
are positive, we have $G_0>0$ and $J_0>0$. This proves
Lemma~\ref{lem:scalar} and completes the lower bound.

\section{Discussion}

The geometric pair uses the coin to choose the scale of the first
excursion. At the fair bias $c=r$, so the two sequences of radii
differ by a full index shift. For $p>1/2$ we have $1<c<r$, and
the more probable search uses the smaller initial radius. The
lower bound explains why allowing the two searches to expand at
different rates cannot improve the ratio.

A further question in \cite[Section~5, Open Problem~1]{krizanc}
concerns a prescribed probability vector on more than two
trajectories. The present proof uses the fact that a turn of $B$
can be matched to a single sequence of $A$ indices. With three
trajectories, separate matches to the other two sequences may
require changes at the same turns. It remains to determine the
sharp ratio for general prescribed weights and whether geometric
searches with a common expansion factor always attain it.

\bibliographystyle{plain}
\bibliography{refs}

@article{beck-newman,
  author  = {Beck, Anatole and Newman, D. J.},
  title   = {Yet more on the linear search problem},
  journal = {Israel Journal of Mathematics},
  volume  = {8},
  number  = {4},
  pages   = {419--429},
  year    = {1970},
  note    = {\href{https://doi.org/10.1007/BF02798690}{doi:10.1007/BF02798690}}
}

@article{kao-reif-tate,
  author  = {Kao, Ming-Yang and Reif, John H. and Tate, Stephen R.},
  title   = {Searching in an unknown environment: An optimal randomized
             algorithm for the cow-path problem},
  journal = {Information and Computation},
  volume  = {131},
  number  = {1},
  pages   = {63--79},
  year    = {1996},
  note    = {\href{https://doi.org/10.1006/inco.1996.0092}{doi:10.1006/inco.1996.0092}}
}

@misc{krizanc,
  author = {Krizanc, Danny},
  title  = {A time-randomness trade-off for search on a line},
  year   = {2026},
  month  = dec,
  howpublished = {\href{https://arxiv.org/abs/2612.17040v1}{arXiv:2612.17040v1 [cs.DS]}}
}

\end{document}